\documentclass[11pt]{article}
\usepackage[margin=1in,a4paper,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,fancyhdr,microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\hypersetup{pdftitle={The first-order value of feedback in robust binary testing at integer times},pdfauthor={Atsuo Sadahiro}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\begin{document}
\begin{center}
{\LARGE\bfseries The first-order value of feedback in robust\\[4pt] binary testing at integer times\par}
\medskip
{\large Atsuo Sadahiro \quad \small\href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426}}
\end{center}
\begin{abstract}
How much can a test save by choosing the next observation time after seeing previous outcomes? We compare randomized fixed schedules and adaptive policies under a hard cost cap, allowing the conditional binary law to vary adversarially at every history. Near the indistinguishability threshold both risks have the same Gaussian leading term. We derive their difference to first order in the distance $\delta$ to that threshold with uniform remainder $O(\delta^{9/8})$ on compact information intervals. The coefficient combines the efficiency loss of a time with a signed third-moment correction. It admits a finite approximation with an explicit truncation bound. For a quadratic irrational frequency and quartic prices we exhibit a sequence with strictly positive limiting coefficient and compute the profile around each switch.
\end{abstract}
\section{Experiment and main result}
Fix $0<p<1$, irrational $0<\theta<1$, and $\alpha>0$. The spectral laws are
\[
 \mu_A=p\delta_0+(1-p)\nu,\qquad \mu_B=\nu,\qquad
 \nu=(\delta_{-\theta}+\delta_\theta)/2.
\]
At each step a policy selects $n\in\{1,2,\ldots\}$ and phase $\phi\in\R$ at cost $n^\alpha$. Conditional on the past and action, the output $Y\in\{-1,1\}$ has mean within $\beta$ of $\int\cos(n\pi x+\phi)\,d\mu(x)$. The constraint holds at every history. The two laws may have different adversarial kernels. Policies may randomize and stop, subject to total cost at most $U$ on every path. Write $R(U)$ for the infimal worst error over laws and kernels, and $B_e=\inf\{U:R(U)\le e\}$ for fixed $0<e<1/2$. Put $\delta=p-\beta$, and take $\delta\downarrow0$ through positive values.

Assume $0\le\beta<p$. Nature chooses conditional kernels based on the realized history and current action. The policy uses fresh private randomness independent of the observation innovations. The fixed class draws a complete feasible list before collecting data, with arbitrary final decision. Earlier stopping can be simulated by ignoring observations. Denote the corresponding risk and budget by $R_{\rm fix}, B_{e,\rm fix}$. All risks use the larger of the two worst conditional-model errors.

At phase zero let $c_n=\cos(n\pi\theta)$. The nominal means are $p+(1-p)c_n$ and $c_n$. Their closest allowed values, using the common midpoint on overlap, have midpoint and gap
\[
 m_n=\tfrac12[p+(2-p)c_n],\qquad r_n=[2\delta-p(1+c_n)]_+ .
\]
When $r_n>0$, $m_n=p-1+O(\delta)$ uniformly. Put $\sigma^2=1-(1-p)^2$ and
\[
 v_n=\frac{r_n^2}{1-m_n^2},\quad h_n=\frac{-2m_nr_n}{1-m_n^2},
 \quad H=\max_n v_n/n^\alpha,\quad I=UH .
\]
The maximum is positive by density modulo two and attained since prices diverge. Write $k_t(z)=(2\pi t)^{-1/2}\exp(-(z-t/2)^2/(2t))$ and let $\Phi$ be the standard normal distribution function.
\newpage
\[
 b_n=Hn^\alpha,\qquad \lambda_n=\frac{1-v_n/b_n}{\delta},
 \qquad d_n^\circ=h_n/\delta .
\]
Here $b_n$ measures price in units of information. The superscript marks a scaled skewness coefficient. The $\lambda_n$ are nonnegative, and $|d_n^\circ|\le C_p$ uniformly for small $\delta$. Choose any maximizer $n_*$, so $\lambda_*=0$. Let $X$ be uniform on $(0,1)$ and $N$ an independent standard normal. Define
\[
 W=\sqrt{X/(1-X)}\,N,\quad g(I)=\Phi(-\sqrt I/2),\quad
 A_\delta(I)=\frac{I k_I(0)}4\,\E\sup_n
 \left\{\frac{(d_*^\circ-d_n^\circ)W}{3\sqrt I}-\lambda_n\right\}.
\]
Here $d_*^\circ=d_{n_*}^\circ$. Its choice has no effect since $\E W=0$. The supremum includes zero and is bounded by a constant times $|W|$, which is integrable.
\begin{theorem}\label{profilegain}
In the original binary model, uniformly for $I$ in compact subintervals of $(0,\infty)$,
\[
 R_{\rm fix}(U)=g(I)+O(\delta^{9/8}),\qquad R(U)=g(I)-\delta A_\delta(I)+O(\delta^{9/8}).
\]
For $I_e=4[\Phi^{-1}(1-e)]^2$,
\[
 \frac{B_{e,\rm fix}}{B_e}-1=
 \frac{\delta A_\delta(I_e)}{I_e|g'(I_e)|}+O(\delta^{9/8}).
\]
Along any sequence with $\delta\downarrow0$ in this risk regime the gain is $o(\delta)$ if and only if, for every fixed $M>0$,
\[
 \sup_{\lambda_n\le M}|d_n^\circ-d_*^\circ|\longrightarrow0 .
\]
\end{theorem}
The criterion applies also to the relative budget difference. It concerns the first-order term. A zero term permits smaller finite gains. In particular, if the second-best relative efficiency gap divided by $\delta$ tends to infinity, the gain is $o(\delta)$. The conclusion needs no quadratic assumption.

\paragraph{Interpretation.}
A competitor loses a fraction $\delta\lambda_n$ of the maximal information per unit price. It can improve the first-order risk if it offers enough variation in the signed coefficient $d_n^\circ$. Strict uniqueness of the best time at each $\delta$ does not rule this out. Conversely, if the second-best relative gap is bounded below by a positive constant, the gain is $O(\delta^{9/8})$ by the truncation estimate in Section 5. We do not claim this exponent is optimal. Appendix A checks the endpoint transfer. Appendices B and C check the terminal and concentration estimates. Appendix D localizes all least favorable priors.

\paragraph{Proof strategy.}
Section 2 reduces robust risk to a finite game. In Section 3 we compare the accumulated log likelihood on a price scale to a normal law, retaining its cubic correction. Section 4 bounds both policy classes using that comparison. Section 5 evaluates the coefficient, and Section 6 constructs actual competing times.
\newpage
\section{A finite endpoint game}
Write $a_n^+,b_n^+$ for the endpoint probabilities of $+1$ under A and B. They are $(1+m_n\pm r_n/2)/2$, respectively, strictly between zero and one by irrationality. Uninformative draws can be simulated privately.
An error pair $(x,y)$ gives the probabilities of deciding B under A and A under B, respectively. Let $K(U)$ be the convex hull of $(0,1),(1,0)$ and all pairs
\[
 \big(a_n^+ x_+ +(1-a_n^+)x_-,\ b_n^+ y_+ +(1-b_n^+)y_-\big),
 \qquad (x_\pm,y_\pm)\in K(U-n^\alpha)
\]
over $n^\alpha\le U$. This finite recursion terminates since each price is at least one. Define $K_{\rm fix}(U)$ by taking the convex hull over schedules fixed before data. For a given schedule use the same recursion with its prescribed next action and the same remaining list on both branches, ending at the segment between the two decisions. Earlier stopping can be implemented by ignoring data.

\begin{theorem}\label{finite}
For either class the exact robust minimax error is
\[
 \min_{(x,y)\in K}\max(x,y)
 =\max_{0\le w\le1}\min_{(x,y)\in K}\{wx+(1-w)y\},
\]
using the corresponding polygon. An optimal policy mixes at most two deterministic phase-zero trees.
\end{theorem}
\begin{proof}
For the lower bound choose the endpoint kernels with means multiplied by $\cos\phi$. This is admissible since it scales the deviation by at most one in magnitude. Independent private signs of conditional mean $\cos\phi$ applied to raw phase-zero observations simulate arbitrary phases without changing costs. Fixing all seeds of this simulation and of the original policy leaves a deterministic raw tree. For a fixed schedule the raw times remain fixed. Thus endpoint errors belong to the indicated polygon. Conversely the recursion describes exactly the randomized raw endpoint experiment by conditioning on the first observation.

Call a point efficient if no other point weakly lowers both errors and strictly lowers one. An efficient vertex is realized by a deterministic tree, since there are finitely many raw trees. Every continuation in it must be efficient among the permitted continuations. Otherwise replacing the subtree improves the root, since every path has positive probability under both endpoints. In the fixed class make this argument within the chosen schedule.

At an informative node the two child pairs must satisfy $x_+\le x_-$ and $y_+\ge y_-$. Indeed if $x_+>x_-$, replace both children by the same mixture of them with plus weight $b_n^+$. This preserves the B error and lowers the A error by $(a_n^+-b_n^+)(x_+-x_-)$. Efficiency excludes this. The other ordering follows by efficiency of both children in their common continuation set. At an uninformative node one may replace both children by the same one. More explicitly, distinct child pairs there would express the root as a strict mixture of distinct root pairs, contradicting extremality. Choose identical subtrees when the pairs agree.

At an informative node the actual plus probability is at least $a_n^+$ under A and at most $b_n^+$ under B. Backward induction with the two orderings bounds each conditional error by its endpoint value against arbitrary admissible histories. This gives robust attainability of every efficient vertex, and randomization preserves the bounds. A minimizing efficient point lies on a vertex or edge of the lower boundary. The equality with the prior formula follows by a supporting line with nonnegative normal at first contact with the expanding square $[0,t]^2$, normalizing the weights to sum to one.
\end{proof}
\newpage
\paragraph{Likelihood representation.} For a prior $0<w<1$ on A and a fixed sensing tree, let $Z$ be the sum of the endpoint log likelihood increments, oriented as A over B. The optimal weighted error is $(1-w)\E_B f(Z+a)$ with $a=\log(w/(1-w))$ and $f(z)=\min(1,e^z)$, by pointwise comparison of the weighted densities. Policy seeds are common to both hypotheses. This identity also applies to enlarged experiments used below. Under B the conditional expectation of the exponential of each auxiliary log likelihood increment is one. By concavity of $x\mapsto\min(1,x)$, appending such an observation cannot increase the overlap. To handle interleaved auxiliary observations, we instead compare decision classes by allowing the original test to ignore all extra data.

\section{A uniform expansion for predictable choices}
Throughout, $I$ ranges over a fixed compact subinterval of $(0,\infty)$. Constants may depend on that interval and $p$. Set
\[
 M=\delta^{-1/8},\qquad \epsilon=\delta^{1/2},\qquad
 L=1+\log(1/\delta),\qquad r_0=\delta M L .
\]
An auxiliary clock runs from zero to $I$ in predictable lengths $b\le C\delta^2$ with a deterministic finite bound on the number of steps for each experiment. Assume $M\delta<1/2$. Zero-length null steps may be deleted. Lengths and labels are measurable before drawing the next outcome. On real steps use the conditional endpoint log likelihood under B, with
\[
 v=(1-\delta\lambda)b,\qquad 0\le\lambda\le M,\qquad d=h/\delta.
\]

On virtual steps use a fresh Gaussian increment $G_{(1-\delta\lambda)b}$ with $0\le\lambda\le M$, $d=0$, where $G_t\sim N(-t/2,t)$. In either case $|d|\le C_p$. Write $S_j,Z_j$ for the cumulative clock and log likelihood, and $X_s=Z_{j-1}$, $\lambda_s=\lambda$, $d_s=d$ for $S_{j-1}\le s<S_j$. Take $X_I=Z_{\rm end}$.

\begin{lemma}\label{clock}
For bounded shifts $a$, uniformly over the indicated experiments,
\[
 \E_B f(Z_{\rm end}+a)=f_I(a)+\delta\int_0^{I-\epsilon}
 \E_B L_{I-s}(X_s+a;\lambda_s,d_s)\,ds+O(\delta^{9/8}),
\]
where $f_t(z)=\E f(z+G_t)$ and
\[
 L_t(z;\lambda,d)=\lambda k_t(z)/2+dD_t(z),\qquad
 D_t(z)=zk_t(z)/(6t).
\]
\end{lemma}
\begin{proof}
\textit{Moments.} For a real draw put $V=Y/(1+m_nY)$ under the midpoint law. Its first three moments are $0,1/(1-m_n^2),-2m_n/(1-m_n^2)^2$. The B density relative to that law is $1-r_n V/2$ and the log likelihood increment is $r_nV+r_n^3 V^3/12+O(r_n^5)$. This is uniform on informative actions. Thus relative to $G_v$ the changes in the first three raw moments are $v h_n(1/12,-1/2,1)+O(\delta^2v)$. Relative to $G_b$ they are, for either step type,
\[
 \delta b\{\lambda(1/2,-1,0)+d(1/12,-1/2,1)\}
 +O(\delta^2 M b).
\]
Indeed $v-b=-\delta\lambda b$ and $b^2=O(\delta^2 b)$. Both third absolute moments are $O(\delta b)$ and fourth moments $O(\delta^2 b)$.
\newpage
\textit{Concentration at deterministic clock positions.}
For any one-Lipschitz function $F$, put $F_t(z)=\E F(z+G_t)$. Convolution of its bounded weak derivative gives $\|F_t^{(k)}\|_\infty\le C_k t^{-(k-1)/2}$ for $1\le k\le4$. With $t_j=\delta^2+I-S_j$, compare $F_{t_j}(Z_j)$ to a Gaussian update at $Z_{j-1}$. Conditional on the past, the Gaussian expectation is $F_{t_{j-1}}(Z_{j-1})$ by the semigroup identity. Taylor expansion through order two bounds the difference of conditional expectations by
\[
 C\delta b_j\{M(1+t_j^{-1/2})+t_j^{-1}\}.
\]
On each step $t_j\le T_s=\delta^2+I-s\le(1+C)t_j$. Summation is therefore bounded by integration in $s$ with no factor for the number of steps. Telescoping gives error $O(r_0)$, including removal of the terminal smoothing at cost $O(\delta)$.

For a deterministic $s<I$, stop just before the step containing $s$ and fill the gap to $s$ with a Gaussian. This is predictable and changes a Lipschitz expectation by $O(\delta)$. The preceding comparison at cap $s$ uses only an upper bound for the cap. Thus
\[
 |\E_B F(X_s)-\E F(G_s)|\le C r_0,\qquad 0\le s\le I .
\]
For $s\ge I/2$ majorize an interval indicator by a linear ramp of width $\sqrt{r_0}$ on each side. Bounded Gaussian density yields
\[
 \sup_y \Pr_B(|X_s-y|\le w)\le C(w+\sqrt{r_0}).
\]
\paragraph{A localized Taylor estimate.}
Distributional differentiation of $f$ followed by smoothing gives
\[
 f_t''=f_t'-k_t,\qquad f_t'''=f_t'-k_t-k_t'.
\]
For $0<t\le I+1$ and any displacement $d$, the absolute second-order Taylor remainder at $z$ is at most
\[
 C|d|^3\left(1+\frac{1}{t(1+|z|/\sqrt t)}\right).
\]
For $|z|\le2\sqrt t$ use the global third derivative bound. For larger $|z|$ and $|d|\le |z|/2$ use Gaussian decay along the segment. Otherwise bound the remainder by $C|d|^2/\sqrt t$ using the second derivative, and use $|d|>|z|/2$.

We use this estimate only near the terminal time. Away from it the signed third moment must be retained.
\newpage
\textit{Terminal region.}
Use the same telescoping comparison for $f$ shifted by $a$. Charge the conditional error on a step uniformly over its clock interval, so that a step straddling $I-\epsilon$ is split proportionally. On $I-\epsilon\le s<I$ the localized remainder bounds the integrated error, divided by $\delta$, by a constant times
\[
 \int_{I-\epsilon}^I
 \left[M(1+T_s^{-1/2})+1+
 T_s^{-1}\E_B(1+|X_s+a|/\sqrt{T_s})^{-1}\right]ds.
\]
Split at $|X_s+a|=T_s^{1/4}$. The expectation is at most $C(T_s^{1/4}+\sqrt{r_0})$. The integral is therefore
\[
 O(M\sqrt\epsilon+\epsilon^{1/4}+\sqrt{r_0}L)=O(\delta^{1/8}).
\]
The smoothing at the terminal state costs $O(\delta(\sqrt\delta+\sqrt{r_0})+\delta^2)$ in expectation. Indeed within $\sqrt\delta$ of the kink use the Lipschitz and concentration bounds. Outside, for displacement at most $\sqrt\delta/2$ use the bounded second derivative on the relevant side and the $O(\delta^2)$ Gaussian drift, with exponentially small tails. Initial smoothing costs $O(\delta^2)$ since $I$ is separated from zero.

\textit{Interior.}
Use the moment expansion through order three. The first correction operators are $(f_t'-f_t'')/2=k_t/2$ and $f_t'/12-f_t''/4+f_t^{(3)}/6=D_t$. For $t=I-s\ge\epsilon$ the integrated Taylor errors divided by $\delta$ are at most
\[
 C\delta\int_\epsilon^I [M(1+t^{-1})+t^{-3/2}]\,dt
 =O(\delta M L+\delta/\sqrt\epsilon).
\]
Here $|t_j-t|\le C\delta^2$ and the fourth derivative is $O(t^{-3/2})$. Replacing $t_j$ by $t$ in the correction costs at most $C\delta^2(M/\sqrt\epsilon+1/\epsilon)$ on this same scale, by differentiating the kernels in $t$. All these bounds are $O(\delta^{1/8})$ or smaller. This proves the lemma.
\end{proof}
If a terminal Gaussian fill of total length at most $C\delta^2$ is used, it can also be removed within the stated error. Conditional on the pre-fill history its sum has Gaussian law for a prescribed total variance. Concentration for the pre-fill state follows from that of the filled state by enlarging the interval by $\sqrt\delta$ and using a Gaussian tail. The same kink estimate applies.
\newpage
\section{Comparison of the two policy classes}
\paragraph{Uniform replacement.}
For $t\ge\epsilon$, the kernels $L_t$ and their pointwise infima over any nonempty set of permitted labels have spatial Lipschitz constant $C(M/t+t^{-3/2})$. Their time variation is bounded locally by $C(Mt^{-3/2}+t^{-2})$. Write $B=M L+\epsilon^{-1/2}$. The integrated cost in the coefficient of replacing $X_s+a$ by $G_s$ inside such a deterministic function is at most $C(r_0+|a|)B$. This replacement is made after taking the infimum, not by asserting independence of the labels and observations. For Gaussian arguments at zero shift, restoring the last $\epsilon$ units costs $O(M\epsilon+\sqrt\epsilon)$: the Gaussian state has bounded density there, $\int k_t=1$ and $\int |D_t|\le C/\sqrt t$.

\paragraph{Controlling the prior.}
For each real sensing rule below with full clock and at most $C\delta^2$ terminal fill, the optimal endpoint decision at prior $w$ has weighted error within $O(\delta M)$ of
\[
 Q_I(w)=(1-w)f_I(\log(w/(1-w)))
\]
on compact interior prior intervals. Indeed the integral in Lemma~\ref{clock} is bounded by $C(M+L)=O(M)$ using the kernel suprema. The Gaussian risk $Q_I$ is symmetric, uniquely maximized at $1/2$, with value $g(I)$. To see the uniform curvature, write it as $\E\min(w e^{G_I},1-w)$. If $p_I$ is the density of $G_I$, differentiation at the moving threshold gives
\[
 Q_I''(w)=-p_I(\log((1-w)/w))/(w^2(1-w)).
\]
The bound $\min(w,1-w)$ keeps maximizing priors in a common interior interval. Consequently each maximizing prior satisfies $|w-1/2|+|a|=O(\sqrt{\delta M})$. In particular
\[
 (r_0+\sqrt{\delta M})B+M\sqrt{\delta M}=O(\delta^{1/8}).
\]
This pays for removing the shift, replacing the state inside a deterministic envelope, and using $1/2$ in place of the prior factor in the correction. For the leading term we use only $Q_I(w)\le g(I)$.

\paragraph{Fixed schedules.}
Assign each observation its actual information length $v_n$ with $\lambda=0$ and fill the unused clock with $G_b$ pieces of length at most $\delta^2$. The labels are deterministic for a deterministic list. After replacement the signed term vanishes since $\E D_{I-s}(G_s)=D_I(0)=0$ by Gaussian convolution. Equal priors thus give the lower bound even after mixing lists, since extra observations can only lower Bayes error.
\newpage
Repeating a maximizing time leaves at most $v_{n_*}=O(\delta^2)$ unused. By the prior argument and Section 2, this gives the matching upper bound $g(I)+O(\delta^{9/8})$.
\subsection*{Two bounds with bounded efficiency losses}
Let $\mathcal C_M$ consist of the actual labels $(\lambda_n,d_n^\circ)$ with $\lambda_n\le M$, and let $\mathcal E_M$ add the labels $(M,d)$ for every $|d|\le C_p$. For a label set $\mathcal S$ containing the reference label define
\[
 J(\mathcal S)=\frac12\int_0^I
  \E\inf_{(\lambda,d)\in\mathcal S} L_{I-s}(G_s;\lambda,d)\,ds .
\]
We claim
\[
 g(I)+\delta J(\mathcal E_M)+O(\delta^{9/8})
 \ \le R(U)\le\
 g(I)+\delta J(\mathcal C_M)+O(\delta^{9/8}). \tag{4.1}
\]

\paragraph{Lower bound, including expensive actions.}
Use equal priors and any raw tree. An action with $\lambda_n\le M$ uses clock length $b_n\le 2v_n=O(\delta^2)$. For any other action assign its real observation length $v_n/(1-M\delta)\le b_n$ and label $(M,d_n^\circ)$. A zero-information draw can be simulated by a seed with no clock charge. Fill the remaining part of $b_n$ with virtual Gaussian steps of length at most $\delta^2$ at label $(M,0)$. Fill any unused final price in the same manner. At each virtual step generate a fresh normal innovation independent of all earlier data, with its scale fixed by the predictable step length. Under A and B use means equal to plus and minus half the assigned variance, respectively, so the virtual observation is its own log likelihood ratio. Future real actions are selected from the original history alone. The original rule ignores all virtual observations, so the enlarged Bayes error is a lower bound. For each action the number of virtual pieces is at most one plus its price clock divided by $\delta^2$. Thus the number of steps is bounded by a constant times $1+U+I/\delta^2$. The total price clock is exactly $I$. Apply Lemma~\ref{clock} at zero shift and bound each integrand below by the infimum over $\mathcal E_M$ before using the Gaussian replacement. This proves the first bound even for policies that spend most of their price on inefficient actions.

\paragraph{Upper bound by a feasible rule.}
The nonempty set $\mathcal C_M$ comes from finitely many times since $v_n=O(\delta^2)$ and $H>0$. At the start of each step with remaining price clock $t$ and log likelihood $z$, choose a minimizing real action for $L_t(z;\lambda,d)$ over $\mathcal C_M$, breaking ties by index. Stop if it does not fit. The remaining clock then has size $O(\delta^2)$. Fill only this remainder with ordinary Gaussian steps of label $(0,0)$ for the expansion. As in Lemma~\ref{clock}, deleting this terminal fill changes the overlap by $O(\delta^{9/8})$ uniformly for bounded shifts.
\newpage

On $I-s\ge\epsilon$ the minimizing label is selected at the start of each step. Comparing its value and the infimum at both times costs at most $C\delta^2(M/\sqrt\epsilon+1/\epsilon)$ after integration by the time variation bound. The pre-step state is constant on the clock interval. If the cap is exhausted exactly, terminate before evaluating $L_0$. The prior and replacement estimates therefore give the upper bound in (4.1) using Theorem~\ref{finite}: for each prior the raw optimum is at most the value of this sensing rule with its optimal terminal decision. The rule itself need not be robust.

\paragraph{Identifying the common limit.}
For $t=I-s$, multiplying the density of $G_s$ by $k_t$ gives $k_I(0)$ times the centered Gaussian density of variance $st/I$. Also $D_t(z)=zk_t(z)/(6t)$. Averaging over $s=IX$ therefore gives
\[
 J(\mathcal S)=\frac{I k_I(0)}4
 \E\inf_{(\lambda,d)\in\mathcal S}
 \left(\lambda+\frac{dW}{3\sqrt I}\right).
\]
Both the full actual set and $\mathcal E_M$ have infimum no larger than that of $\mathcal C_M$. Their differences from it, before taking expectation, are at most
\[
 \left(\frac{2C_p|W|}{3\sqrt I}-M\right)_+ .
\]
This follows by using the reference action and the fact that every added label has penalty at least $M$. For $x>0$ conditioning on $N$ gives $\Pr(W>x)=\int_0^\infty y^2\varphi(y)/(y^2+x^2)\,dy\le1/(2x^2)$, where $\varphi$ is the standard normal density. Integrating the two-sided tail shows that the expectation of the bound is $O(1/M)=O(\delta^{1/8})$. Since the reference term has zero mean, (4.1) yields the asserted adaptive risk.

The coefficients $A_\delta$ are uniformly bounded and Lipschitz on compact cap intervals by $\E|W|<\infty$ and the bounded slopes. Bracket the target with
\[
 I=I_e-\delta A_\delta(I_e)/|g'(I_e)|\ \pm\ C\delta^{9/8}.
\]
For sufficiently large constant $C$, Taylor expansion and monotonicity trap $HB_e$ between these values since $g'(I_e)<0$. The same argument without the linear shift works for $HB_{e,\rm fix}$. Division proves the relative budget formula even with discrete prices.

For the vanishing criterion use a separate fixed cutoff $K>0$. Inside $\lambda_n\le K$ the expected gain tends to zero if the indicated spread does, and outside the extra gain is $O(1/K)$. Send $K$ to infinity. Conversely if the spread stays bounded below on a subsequence at some fixed cutoff, a single such competitor gives a positive lower bound in expectation by the unbounded symmetric tails of $W$. This completes Theorem~\ref{profilegain}.

\paragraph{Interpretation of the error rate.}
The powers $1/8$ and $1/2$ in the choices of $M$ and $\epsilon$ balance three errors: $1/M$ for expensive actions, $M\sqrt\epsilon$ for the terminal variance perturbation and $\epsilon^{1/4}$ from localization. The proof bounds all three simultaneously. It does not interchange a fixed-cutoff limit with a growing cutoff.
\newpage
\section{Computing the coefficient with several actions}
The supremum in Theorem~\ref{profilegain} can be evaluated by truncation followed by a finite sum. The first controls which actions to inspect. The second formula below evaluates the resulting finite envelope exactly, including simultaneous ties.

\begin{theorem}\label{many}
Fix $0<M<1/\delta$ and restrict $A_\delta(I)$ to $\lambda_n\le M$, obtaining $A_{\delta,M}(I)$. For $|d_n^\circ|\le C_p$,
\[
 0\le A_\delta(I)-A_{\delta,M}(I)\le \frac{k_I(0)C_p^2}{9M}.
\]
To enumerate the restricted set it suffices to inspect integers satisfying
\[
 n^\alpha\le\frac{\sup_j v_j}{H(1-M\delta)}.
\]
An upper bound for the numerator and a positive lower bound for $H$ also suffice. Form the upper envelope of the retained lines $q_n x-\lambda_n$, where $q_n=d_*^\circ-d_n^\circ$. List its distinct finite breakpoints $t_i$ and the positive jumps $J_i$ of its slope. Then
\[
 A_{\delta,M}(I)=
 \frac{e^{-I/8}}{24}\sum_i J_i
     e^{a_i^2/2}\Phi(-a_i),\qquad a_i=3\sqrt I\,|t_i|.
\]
\end{theorem}
\begin{proof}
The index bound follows directly from $v_n\ge Hn^\alpha(1-M\delta)$. For example for sufficiently small $\delta$ the midpoint variance is at least $\sigma^2/2$ on informative actions, so $8\delta^2/\sigma^2$ bounds the numerator. One informative action supplies a lower bound for $H$.

Write $C(a)=\E(W-a)_+=\sqrt{\pi/2}\,e^{a^2/2}\Phi(-a)$ for $a\ge0$ as verified below. For $a>0$, bounding the Gaussian tail integral by inserting the factor $u/a$ on $u\ge a$ gives $C(a)\le 1/(2a)$. With $Q=2C_p/(3\sqrt I)>0$ the loss in the expected supremum is at most
\[
 \E(Q|W|-M)_+=2Q C(M/Q)\le Q^2/M
\]
because the retained reference line is zero. Multiplication by $I k_I(0)/4$ proves the first claim. If $C_p=0$ the coefficient vanishes.
\newpage
Let $P$ denote the finite envelope. It satisfies $P(0)=0$. With $\gamma$ its right derivative at zero, the following identity holds even for concurrent intersections:
\[
 P(x)=\gamma x+
 \sum_{t_i>0}J_i(x-t_i)_+
 +\sum_{t_i\le0}J_i(t_i-x)_+ .
\]
Both sides agree at zero, have right slope $\gamma$ there, and have identical slope jumps. A line attaining the maximum only at one point contributes no extra interval. Since $W$ is symmetric and integrable, evaluating at $W/(3\sqrt I)$ and taking expectations eliminates the linear term and gives $J_i C(a_i)/(3\sqrt I)$ per jump. Simplifying the prefactor proves the formula. Changing the reference shifts all slopes equally and leaves every jump and breakpoint unchanged.
\end{proof}

\paragraph{Why the best single comparison may miss part of the gain.}
Consider a test set of three lines $-x-1,0,x-1$. The envelope is $(|x|-1)_+$. Both breakpoints contribute, so the gain is twice that obtained by keeping the reference and either one competitor. This is an algebraic test of the coefficient functional. We do not assume this particular set is realizable by the harmonic model. The two-action reduction in Section 6 requires all other penalties to diverge or a separate argument controlling their contribution.

\paragraph{Checks of the reduction.}
The script \texttt{audit20.py} compares a slope-ordered stack to a direct intersection of all dominance inequalities. It tests all 3,840 subsets of $\{-1,0,1,2\}\times\{0,1,2\}$ in slope and penalty containing a zero penalty. Checks include parallel lines, coincident crossings, choice of reference, the two unbounded rays and every breakpoint. It also tests the pathwise split for large prices in (4.1), including zero information. These rational tests exercise deterministic algebra. The stochastic approximation still relies on the uniform estimates in Sections 3 and 4.

\paragraph{Positive-part integral.}
Condition on $N=y>0$. For $x>0$,
\[
 \Pr(W>x)=\int_0^\infty\frac{y^2}{y^2+x^2}\varphi(y)\,dy
 =\frac12-x\sqrt{\pi/2}\,e^{x^2/2}\Phi(-x),
\]
where $\varphi$ is the standard normal density. For the last equality insert
$1/(y^2+x^2)=\int_0^\infty e^{-u(y^2+x^2)}du$, integrate the Gaussian and substitute $v=x\sqrt{1+2u}$. The right side is the negative derivative of $\sqrt{\pi/2}\,e^{x^2/2}\Phi(-x)$, which tends to zero at infinity by the Gaussian tail bound. Integrating proves the formula, including $a=0$ by continuity.
\newpage
\section{A transition at a quadratic irrational}
Suppose only two times can matter to first order: one attains $H$, the other has penalty $\lambda$, and the infimum of all remaining penalties tends to infinity. Write $D=|d_1^\circ-d_2^\circ|$ for their spread in this paragraph. For $D>0$ put $a=3\sqrt I\,\lambda/D$. Then
\[
 \boxed{\displaystyle
 \frac{R_{\rm fix}(U)-R(U)}{\delta}
 =\frac{e^{-I/8}D}{24}\,e^{a^2/2}\Phi(-a)+o(1).}
\]
Use zero for the displayed main term if $D=0$. Indeed the supremum reduces in expectation to $D\,\E(W-a)_+/(3\sqrt I)$ up to a vanishing error. 
The integral in Section 5 gives the result. At exact equality the factor $\Phi(0)$ is $1/2$.
\paragraph{Decision boundary.}
For two actions the auxiliary rule pays a positive penalty only when the sign of $z$ favors the other action and $|z|>3t\lambda/D$. The threshold falls with remaining information $t$. At a tie it reduces to the sign rule. This describes the endpoint comparison used in the proof, without asserting that the same tree is robust against every history-dependent perturbation.

\paragraph{Lattice for $\theta=1/\sqrt2$.}
For $n\in\Z$ and odd $m$ write $u=(n+\sqrt2 m)/2$, $v=n/\sqrt2-m$. Then $|uv|=|n^2-2m^2|/(2\sqrt2)$ is bounded away from zero. Multiplication of $n+\sqrt2m$ by $\rho=3+2\sqrt2$ maps the lattice bijectively to itself and scales $(u,v)$ by $(\rho,\rho^{-1})$. Here $v$ is a signed arithmetic error, distinct from $v_n$.
Put $u_0=(1+\sqrt2)/2$, $v_0=1/\sqrt2-1$. Move each pair with $u>0$ to $u_0\le u<\rho u_0$. A pair with $|v|\ge|v_0|$ is dominated by $(u_0,v_0)$, and dominance persists under scaling both points by the same iterate. In the remaining closed strip $|v|\le|v_0|$, inversion gives $0\le n\le8$, $0<m<7$. Indeed $n=u+v/\sqrt2$ and $m=u/\sqrt2-v/2$. Checking odd $m$ leaves only $(1,1)$ and $(4,3)$, including the baseline. Their forward families have times
\[
 1,7,41,239,\ldots \qquad\text{and}\qquad 4,24,140,816,\ldots
\]
for the limiting envelope.

For $\alpha=4$ and $h=\sqrt\delta$, the limiting expression for the standardized score $\sigma\sqrt{v_n}/(n^2\delta^2)$ with $n>0$ is
\[
 [2-p\pi^2(v/h)^2/2]_+(hu)^{-2}.
\]
Indeed informative actions have $|v|=O(h)$ at the nearest odd $m$, $hn=hu+O(h^2)$ and the midpoint variance tends to $\sigma^2$. On compact positive ranges of $hu$ the expansion is uniform by Taylor's theorem. Conversely any lattice branch on such ranges with $|v|=O(h)$ gives an actual positive time for small $h$. The score decreases in both $u$ and $|v|$ on positive branches.
\newpage
Let $\alpha=4$, $r=2+\sqrt2$, $a=r^{-2}$, $b=4a$, $c_0=\rho^{-2}$. For an iterate j of the first pair set $z=p\pi^2v_0^2\rho^{-2j}/(4\delta)$. Since $u_0^2v_0^2=1/8$, the envelope in units $64/(p\pi^2)$ is the maximum over all j of
\[
 [z(1-z)]_+,\qquad [az(1-bz)]_+ .
\]
The next first-family value is $[c_0z(1-c_0z)]_+$. After division by $z$, consecutive lines have decreasing intercepts and decreasing absolute slopes. The successive crossing abscissae are
\[
 Z=\frac{1-a}{1-ab}=\tfrac12+\tfrac{5\sqrt2}{16},
 \qquad W=\frac{a-c_0}{ab-c_0^2}=1+\tfrac{11\sqrt2}{16}.
\]

Since $c_0 W<Z<W$ (here $W$ denotes the second crossing only), adjacent crossings are ordered across all iterates. Chaining the comparisons shows that at $Z$ only the first two branches are maximal. All discarded points have strict domination when positive.

In a small closed neighborhood of $Z$, the first branch stays bounded below. Every action within a sufficiently small fixed tolerance of the maximum has $|v|=O(h)$, $hn$ bounded above by the score bound and $hu$ bounded away from zero by the norm bound. Rescaling back by $j$ steps places all these points in one compact rectangle, hence a common finite list. All other scores are therefore uniformly separated from the top two after shrinking the neighborhood. The limiting pair crosses transversely. By continuity there are exact efficiency ties at $z_j\to Z$, with
\[
 \delta_j=p\pi^2v_0^2\rho^{-2j}/(4z_j),\qquad
 D\longrightarrow d_*=\frac{4(1-p)Z(1-b)}{\sigma^2}.
\]
The spread follows by dividing the two residuals by $\delta_j$, giving limits $2(1-Z)$ and $2(1-bZ)$. Thus the limiting normalized risk gap at $I\to I_0>0$ is $d_*e^{-I_0/8}/48$, and the relative budget coefficient is obtained by setting $I_0=I_e$ and dividing by $I_e|g'(I_e)|$.
\subsection*{Width of the transition in the quartic example}
Let $\delta_j,z_j$ be the exact ties above. Keep the same iterate but set $z=z_j+y\delta_j$ at fixed real $y$, so the new distance is $\delta=\delta_j z_j/z$. In the notation above write $E_A,E_B$ for the two refined efficiencies $v_n/n^4$. Near $Z$,
\[
 \frac{E_B}{E_A}\longrightarrow
 \left(\frac{a(1-bz)}{1-z}\right)^2,\qquad
 K=\frac{2(1-b)}{(1-Z)(1-bZ)}=\frac{256\sqrt2-128}{7}.
\]
The convergence holds with one derivative. Indeed each positive residual divided by $\delta$ is affine in $z$ with converging coefficients, and the nominal midpoint and time ratio do not depend on $z$. The derivative of the log ratio at the limiting crossing is $K$. Since the exact log ratio vanishes at $z_j$, the inferior action's penalty tends to $K|y|$, while the spread tends to $d_*$. The finite-list separation above persists in this neighborhood.
\newpage
For $I\to I_0>0$, put $x=3\sqrt{I_0}Ky/d_*$. Relative to the limiting tie coefficient the gain tends to
\[
 \mathcal R(x)=2e^{x^2/2}\Phi(-|x|).
\]
Here the normalized risk gap is divided by $d_*e^{-I_0/8}/48$. For the relative budget gap the same profile holds after normalization by its tie coefficient and taking $I_0=I_e$. If $z\to Z$ but $|z-z_j|/\delta_j\to\infty$, the penalty diverges by the same derivative estimate, so the first-order gain vanishes.

\begin{center}
\includegraphics[width=.9\linewidth]{gainplot.pdf}

\small The horizontal axis is $x$, with the sign of $z-z_j$. Points show the values checked by interval evaluation and separate numerical integration in \texttt{gain.py}. The fractions at $|x|=1,2,3$ are approximately $0.5232,0.3362,0.2430$.
\end{center}
This is a local asymptotic statement. An offset of order $\delta_j$ in $z$ corresponds to order $\delta_j^2$ in the distance $\delta$, since $\delta-\delta_j=-y\delta_j^2/z$. The calculation describes the width around each moving tie and does not give a global rate outside these neighborhoods.

\paragraph{Numerical checks.}
At $p=1/2$ the spread tends to $7\sqrt2/6$. The script \texttt{rate.py} brackets the first nine pair crossings by outward interval evaluation and checks global dominance at the first six using a finite scan and a price bound. The tests in \texttt{gain.py} also evaluate six offsets per crossing. These checks concern the efficiency geometry, not a numerical simulation of the asymptotic risk.
\newpage
\section{Relation to earlier results}
Hayashi \cite{hay} studies exponential error rates for adaptive channel discrimination. The fixed-sample binary exponent of Nitinawarat, Atia and Veeravalli \cite{nav} is another important benchmark. Here a fixed error target is maintained by increasing the price cap as the informative gaps shrink. Even the time index of the best action can diverge. A difference of order $\delta$ in the risks is compatible with equal leading Gaussian limits.

Hirano and Porter \cite{hp} give asymptotic representations in batched adaptive experiments. Adusumilli studies power following sequential experiments \cite{adu} and continuous-time Gaussian representations for adaptive allocations \cite{aduc}. The distinction to track in our comparison is the next term after the Gaussian risk. The relative efficiency loss and the signed third-moment contribution enter on the same scale in Lemma~\ref{clock}. At a tie the skewness contribution cancels for fixed schedules at equal priors but can survive feedback. The weighted maximum in Theorem~\ref{profilegain} quantifies that difference for the binary model of Section 1.

The Lipschitz comparison in Section 3 is related to martingale normal approximations in Wasserstein distance \cite{rollin,guo}. The log-free estimate here uses the special overlap function with a single kink. It is not a uniform log-free rate over Lipschitz test functions. Likewise the finite envelope identity in Section 5 uses elementary convexity. Its role is to evaluate the coefficient after the stochastic comparison.

For the minimax framework and least favorable distributions see the survey \cite{fzp}. The history-dependent adversary is related to adversarial testing \cite{bhlp}. The exact endpoint reduction also uses the binary observation and the phase simulation. Quadratic scaling of dominant harmonics occurs in other settings \cite{dgg}, and parity-constrained approximation is studied in \cite{kll}. Here the arithmetic example supplies a sequence of actual efficiency ties for which the feedback coefficient is nonzero.

Earlier work by the author \cite{critical} considers binary Fourier observations with time-dependent prices and allows small conditional biases. There the hypotheses are composite and the target is a budget order near a geometric transition. Here the pair is specified, time is integral, and the bias approaches the threshold of indistinguishability. We compare fixed and adaptive risks at the same cap. No bound from \cite{critical} is used in the proof.

\paragraph{Limitations.}
The expansion holds under a cap on each path. A constraint only on expected price would require a different lower bound. We fix the two spectral laws and do not address general composite hypotheses. The coefficient describes the value of feedback and does not certify that a given endpoint tree attains this value against every conditional perturbation.

\paragraph{Computational checks.}
The diagnostic scripts mentioned in the text are kept separately from the TeX source package. The analytic arguments do not require the scripts.

\paragraph{Use of artificial intelligence.}
OpenAI ChatGPT (Codex) was used extensively to develop mathematical arguments, draft and revise the text, search for references, write computational checks and review the results.
\newpage
\appendix
\section{Two ways an endpoint argument can fail}
\paragraph{The endpoint pair need not be worst for a given tree.}
Take $\alpha=1$, $p=1/2$, $\beta=1/10$, and $\cos(\pi\theta)=-3/10$. This is an irrational frequency because $2\cos(\pi\theta)$ would otherwise be a rational algebraic integer. At time three $c_3=99/125$. The nominal means are $112/125$ and $99/125$. The admissible intervals overlap. For the phase-zero rule deciding A on a plus, the B error under the common midpoint is $461/500$, while its true worst B error is $473/500$. In particular the optimum transfer of Section 2 cannot be justified by claiming equality for each tree.

\paragraph{Uninformative branches and randomization.}
At a node with equal endpoint probabilities the two posterior weights coincide. One cannot deduce child ordering by dividing by their difference. The vertex argument in Section 2 handles this case. Alternatively, simulate the common endpoint draw using private randomness and keep a prescribed time slot as an ignored observation when necessary. The simulated outcome, and not the adversarial outcome, is passed to the continuation. This preserves the fixed class. For a deterministic extremal representative one can also choose identical children as in Section 2.

\paragraph{A second check on informative nodes.}
Every efficient vertex of a finite error polygon minimizes some weighted error with both weights strictly positive. Indeed a supporting normal can be chosen between the adjacent tradeoff slopes, with a sufficiently extreme finite ratio at either end. At any reached informative node let $w_+,w_-$ denote the posterior probabilities of A after a plus or a minus under these endpoints. They obey $0<w_-<w_+<1$. The two children minimize the corresponding conditional weighted errors over the same continuation set, since a strict improvement would lower the root objective. If $u=x_+-x_-$ and $v=y_+-y_-$, optimality gives
\[
 w_+u+(1-w_+)v\le0,\qquad w_-u+(1-w_-)v\ge0.
\]
The affine function of the weight is nonincreasing and hence $u\le0\le v$. This also covers a tie at either posterior. For a fixed schedule both comparisons are within that schedule.

\paragraph{Finite falsification test.}
At cap three, \texttt{reject.py} enumerates deterministic phase-zero trees, including stopping, and fixed lists in both time orders. It maximizes each conditional error over its own probability interval at every node. Across 120 parameter triples, the lower efficient chains of the endpoint and worst-error pairs agree in all 240 class comparisons, although 167,986 of 254,880 rows differ before taking the chains. These counts include redundant policies. Convex mixtures of the worst pairs give achievable upper bounds. Equality of efficient chains with the endpoint lower bound certifies the value on this grid.
\newpage
\section{A second terminal estimate for Lemma~\ref{clock}}
We verify the part of the comparison nearest the kink independently of the localized Taylor remainder in Section 3. Use $S_j,t_j,T_s,r_0,L$ as there, with $b=b_j>0$, $t=t_j$ and $z=Z_{j-1}+a$. Let $\mathcal F_{j-1}$ contain the chosen action and clock length, but not the new innovation. We use the following exact identity for the signed telescope:
\[
 \E_B f_{\delta^2}(Z_{\rm end}+a)-f_{I+\delta^2}(a)
 =\E_B\sum_j\left\{
 \E_B[f_t(z+\ell_j)\mid\mathcal F_{j-1}]-f_{t+b}(z)
 \right\}.
\]
The variables on the right are evaluated at step $j$. Predictable indicators may restrict the sum to steps before stopping. For each summand, integrating its value divided by $b$ over $[S_{j-1},S_j)$ reproduces it pathwise. This is why splitting a straddling step does not condition on its outcome.

The Gaussian evolution satisfies $\partial_t f_t=-k_t/2$, by its drift and variance and the identity $f_t''-f_t'=-k_t$. On virtual steps the conditional comparison is exactly
\[
 \frac12\int_{t+(1-\delta\lambda)b}^{t+b} k_u(z)\,du ,
\]
bounded by $C\delta M b/\sqrt t$. For a real step, expand only the actual draw to second order. Its first two moments are $-b/2+O(\delta M b)$ and $b+O(\delta M b)$. The two leading terms give $-b k_t(z)/2$. The deterministic Gaussian update differs from this increment by at most $Cb^2 t^{-3/2}$ since $\|\partial_t k_t\|_\infty\le Ct^{-3/2}$ for bounded positive $t$. A global use of this last estimate would be too costly. Instead use the pointwise bound
\[
 |\partial_u k_u(z)|\le C t^{-3/2}e^{-c z^2/t}\quad(t\le u\le t+b),
\]
which follows from $b\le C\delta^2\le Ct$ and the explicit kernel. Likewise $|\ell_j|\le C\delta\le C\sqrt t$ for real steps. Thus on the Taylor segment $|f_t'''|\le C(1+t^{-1}e^{-c z^2/t})$. The moment bound on $|\ell_j|^3$ and $b/\sqrt t\le C\delta$ give the combined error bound
\[
 C\delta b\left[M(1+t^{-1/2})+t^{-1}e^{-c z^2/t}\right].
\]
\newpage
\paragraph{Averaging over positions.}
At deterministic $s\ge I-\epsilon$, the concentration estimate in Section 3 implies
\[
 \E_B \exp(-c'|X_s+a|^2/T_s)
 \le C(\sqrt{T_s}+\sqrt{r_0}).
\]
Indeed partition absolute distances into intervals $[j\sqrt{T_s},(j+1)\sqrt{T_s})$ for $j\ge0$, bound each probability by $C((j+1)\sqrt{T_s}+\sqrt{r_0})$ and sum with weights $\exp(-c'j^2)$. Since $t$ and $T_s$ are comparable, the total terminal comparison error is bounded by
\[
 C\delta\int_{I-\epsilon}^I
 \left[M(1+T_s^{-1/2})+T_s^{-1/2}
                   +\sqrt{r_0}/T_s\right]ds
 \le C'\delta(M\sqrt\epsilon+\sqrt{r_0}L).
\]
With the choices in Section 3 this is $O(\delta^{9/8})$. This argument separates the unbounded Gaussian increments from the bounded binary increments. In particular, it never invokes a uniform bound on a Gaussian outcome.

\paragraph{Small terminal fills.}
For the upper bounds the decision to stop, and hence the entire residual length $r\le C\delta^2$, is known before drawing any terminal innovations. Conditional on that history the terminal sum is $G_r$. With $Z$ the pre-fill log likelihood the same evolution identity gives
\[
 0\le f(Z+a)-f_r(Z+a)=\tfrac12\int_0^r k_u(Z+a)\,du .
\]
The integral is at most $C\delta$ everywhere and at most $C\delta e^{-c/\delta}$ when $|Z+a|>\sqrt\delta$. The probability of the complementary interval is at most $C(\sqrt\delta+\sqrt{r_0})$ by the concentration of $X_I$ and the conditional Gaussian tail. The expected difference is therefore $O(\delta^{9/8})$. This reasoning is confined to a prescribed terminal variance. In the lower bound interleaved virtual observations are retained and ignored by the original decision rule. They are not removed by conditioning on the eventual sequence of clock lengths.

\paragraph{What the check establishes.}
The localized estimate and the evolution argument both need concentration on the clock. Appendix C supplies a separate derivation of a sufficient bound. They provide different controls of the terminal comparison, not two independent proofs of the full theorem. The exponent $9/8$ is an upper-bound exponent for the remainder. No lower bound on that remainder is claimed.
\newpage
\section{A Fourier check of concentration}
Under the assumptions of Lemma~\ref{clock}, uniformly for $I/2\le s\le I$,
\[
 \sup_y\Pr_B(|X_s-y|\le w)\le C(w+\sqrt\delta),\qquad w\ge0 .
\]
This bound uses the conditional moments and the predictable mesh, without the Lipschitz comparison in Section 3. It concerns intervals, including atoms at $w=0$.

Put $\psi(u)=-(u^2+iu)/2$, $T=\delta^{-1/2}$. Stop at the last completed step before or at $s$, with index $J$ and $S_0=Z_0=0$. Then $X_s=Z_J$ and $0\le s-S_J\le C\delta^2$. For $s=I$ use the full sum. The event that step $j$ is included is known before drawing its increment. Compare
\[
 Y_j=\exp\{iuZ_j+\psi(u)(s-S_j)\}
\]
at successive completed steps. The conditional characteristic function differs from $e^{\psi(u)b_j}$ by at most
\[
 C\delta b_j\{M(|u|+u^2)+|u|^3\}
\]
by second-order Taylor expansion of the complex exponential and the third absolute moments in Section 3. For $|u|\le T$ the pathwise weights satisfy
\[
 \sum_{j\le J}b_j e^{-u^2(s-S_j)/2}
 \le e^{C\delta^2 T^2/2}\int_0^s e^{-u^2(s-v)/2}\,dv
 \le C\min(1,u^{-2})
\]
with the natural convention at zero. Telescoping conditional expectations and removing the last exponential factor of length $s-S_J$ yields
\[
 |\E_B e^{iuX_s}-e^{s\psi(u)}|
 \le C\big[\delta(M+|u|)+\delta^2(|u|+u^2)\big].
\]
Since $s$ is bounded below, the integral of $|\E_B e^{iuX_s}|$ over $[-T,T]$ is at most $C(1+\delta MT+\delta T^2+\delta^2 T^3)=O(1)$.

To conclude put $h=\max(w,1/T)$. The function
\[
 K(x)=\int_{-1}^1(1-|v|)e^{ivx}\,dv
     =\left(\frac{\sin(x/2)}{x/2}\right)^2
\]
is nonnegative and bounded below by a positive constant on $[-1,1]$. Bound the probability by $C\E_B K((X_s-y)/h)$ and change variables to $u=v/h$. This gives the stated estimate. No conditioning on the full random partition is used.
\newpage
\section{Uniformity over priors after policy optimization}
Write $V_{\rm fix}(w),V(w)$ for the two inner minima in Theorem~\ref{finite}. These are weighted errors in the endpoint games. For either function $V_c$ the following stronger localization holds for \emph{every} maximizing prior:
\[
 |w_{\max}-1/2|=O(\delta^{9/16}),\qquad
 0\le\max_w V_c(w)-V_c(1/2)=O(\delta^{9/8}).
\]
This statement allows ties and does not differentiate an optimized risk curve.

\begin{proof}
In either class the equal-prior lower bound in Section 4 is attained to $O(\delta^{9/8})$ at equal priors by its upper-bound sensing rule. Explicitly, denote the weighted endpoint error of that rule with optimal terminal decision by $T_c(w)$. For the fixed class use repetition. For feedback use the rule minimizing $L_t(z;\lambda,d)$ at zero shift, held fixed across priors. At $1/2$ the lower and upper coefficients agree up to $O(1/M)$ by the tail estimate in Section 4. Hence
\[
 0\le T_c(1/2)-V_c(1/2)\le C\delta^{9/8}.
\]
This step requires only the equal-prior comparisons, with no information about the location of maximizing priors.

Let $h=|w-1/2|$. Since $V_c(w)\le\min(w,1-w)$ and $V_c(1/2)=g(I)+O(\delta)$ is bounded below uniformly, all maximizers lie in a common compact interior interval. There $|a|\le C h$. Apply Lemma~\ref{clock} to the same rule at $w$ and $1/2$. The state under B and the chosen labels are identical in law. Using the spatial Lipschitz estimate for each realized label and the integrated supremum bound for the change of prior factor gives
\[
 T_c(w)-T_c(1/2)\le Q_I(w)-Q_I(1/2)
       +C\delta (B+M)h+C\delta^{9/8},
 \qquad B=M L+\epsilon^{-1/2}.
\]
The Gaussian curvature on the compact interval is uniformly negative. Combining the inequalities, $V_c(w)\le T_c(w)$ and $B+M=O(\delta^{-1/4})$ give
\[
 V_c(w)-V_c(1/2)\le -c h^2+C\delta^{3/4}h+C\delta^{9/8}
 \le -\tfrac c2 h^2+C'\delta^{9/8}.
\]
At any maximizer the left side is nonnegative. This proves both bounds.
\end{proof}
This supplies a second route from equal priors to the minimax expansion. The argument localizes the maximizers of the full games, whereas Section 4 only needs those of the selected sensing rules. Neither bound asserts an optimal exponent for the displacement.
\end{document}